\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\PSq}{\mathrm{PSq}}
\newcommand{\Semi}{\mathrm{Semi}}
\newcommand{\lean}[1]{{\ttfamily\begingroup\def\_{\textunderscore\allowbreak}#1\endgroup}}

\title{One equation in addition and the number-of-divisors function is undecidable}
\author{David R. Jones}
\email{davidrjones77@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $\tau$ be the number-of-divisors function. No algorithm decides whether a single equation built from
addition, constants and nonnested applications of $\tau$ has a solution in the natural numbers.
With one variable as a parameter, such equations define exactly the computably enumerable sets. We prove both results end to end
in Lean~4. An elementary sieve supplies enough squares with bounded divisor count to define multiplication,
and a weighted sum combines the tests into one equation.

The same conclusions hold for $\sigma+\varphi$, where $\sigma$ sums the divisors and $\varphi$ is Euler's
totient function. This proof uses a corollary of Green and Tao on linear equations in primes, stated as an
explicit hypothesis in Lean.
\end{abstract}

\maketitle

\section{Introduction}

By the work of Davis, Putnam, Robinson and Matiyasevich \cite{DPR61,Mat70,Davis73} there is no algorithm deciding
whether a polynomial equation has a solution in natural numbers. Replacing multiplication by an arithmetic function
gives other natural decision problems. Pasten \cite[Ch.~8, Cor.~197]{Pas14} proved that multiplication over $\Z$
is positive-existentially definable from addition and either the number-of-divisors function $\tau$ or the
sum-of-divisors function $\sigma$, each extended by zero on nonpositive inputs. An independent proof over $\N$
appears in \cite{Jon26}. This gives undecidability for finite systems of equations. Both proofs use primes and
squares. For $n\ge1$, $\tau(n)=2$ detects primes and odd $\tau(n)$ detects squares.

Hilbert asked about a single equation. For polynomials, a system $P_1=\dots=P_k=0$ is equivalent to
$P_1^2+\dots+P_k^2=0$, but this step needs multiplication. For $\sigma$, a finite system can be combined into one
equation in which $\sigma$ is nested twice \cite[Theorem~B]{Jon26}; whether the same is possible without nesting is
asked in \cite[Question~10.1]{Jon26}, and that class contains the odd perfect number equation $\sigma(2y+1)=4y+2$.
We answer the analogous question for depth-one equations in $+$ and $\tau$.

Throughout, $\tau(n)$ is the number of divisors of $n$ for $n\ge1$ and $\tau(0)=0$. A \emph{$(+,\tau)$-term} is built
from variables and natural-number constants by $+$ and $\tau$. Its \emph{depth} is the largest number of nested
applications of $\tau$; a term has depth at most one if $\tau$ is applied only to $\tau$-free terms. A
$(+,\tau)$-equation $s=t$ has depth at most one if $s$ and $t$ do.

\begin{mainA}
There is no algorithm which decides whether a single $(+,\tau)$-equation of depth at most one has a solution in
$\N$. Moreover, for every computably enumerable set $W\subseteq\N$ there is such an equation $e(x_0,\bar y)$ such that
$a\in W$ if and only if $e(a,\bar y)$ has a solution in $\bar y$; in particular, there is one such equation whose
solvability is not a computable function of the parameter $x_0$.
\end{mainA}

\begin{mainB}
For every $(+,\tau)$-equation $e(x_0,\bar y)$, of any depth, the set of $a$ such that $e(a,\bar y)$ has a solution is
computably enumerable. Hence the sets defined by single $(+,\tau)$-equations of depth at most one, with one variable as
a parameter, are exactly the computably enumerable sets.
\end{mainB}

Theorem~A is the main result. Its proof uses the parity of $\tau$ to recognize squares. For the
sum-of-divisors function $\sigma$ we know no such test: for a prime $p$, the difference $\sigma(p^2)-p^2=p+1$ grows
with $p$. Adding Euler's totient function $\varphi$ cancels the term in $p$, since $\varphi(p^2)=p^2-p$. Writing
$\psi=\sigma+\varphi$, we have
\[
  \psi(n)-2n=1 \quad\Longleftrightarrow\quad n\text{ is the square of a prime}
\]
by Lemma~\ref{lem:psilevels}. This gives a fixed test for prime squares and leads to a second way to
define multiplication. The depth-one question for $\sigma$ alone remains open \cite[Question~10.1]{Jon26}.

We take $\sigma(0)=\varphi(0)=0$ and define $(+,\psi)$-terms and their depth as for $\tau$.

\begin{mainC}
Theorems~A and~B hold with $\tau$ replaced by $\psi=\sigma+\varphi$.
\end{mainC}

The elementary sieve in the proof of Theorem~A supplies integers with boundedly many prime factors.
For Theorem~C we need simultaneous prime values of a family of linear forms with fixed linear parts. We obtain them from
a qualitative consequence of the Green--Tao theorem on linear equations in primes
(Theorem~\ref{thm:gt}). Green and Tao \cite{GT10} proved it for systems of complexity $s$ assuming the inverse
conjecture for the Gowers $U^{s+1}$ norm and the M\"obius--nilsequences conjecture of step $s$. For $s\le2$ both were
already known, the inverse conjecture for $U^3$ by \cite{GT08}. Green, Tao and Ziegler \cite{GTZ12} proved the inverse
conjecture for every $s$, and Green and Tao \cite{GT12} the M\"obius--nilsequences conjecture.

\paragraph{Novelty.} We claim no novelty for the results here. We know of no earlier treatment of single
$(+,\tau)$-equations of depth one, but our search of the literature was targeted, not exhaustive.

\subsection*{Method}
Finitely many conditions $l=r$ whose \emph{deficit} $r-l$ is bounded above under every assignment are equivalent to
one weighted equation (Lemma~\ref{lem:merge}). A test $\tau(x)+y=b$, with a constant $b$ and a slack variable $y$, is
of this kind. Linear equations reduce to the power-of-two test $\tau(2n)=\tau(n)+1$ for $n\ge1$.
The parity test $\tau(x)=2m+1$ has unbounded deficit. Its truncation $\tau(x)+2y=2D+1$ has bounded deficit
and accepts exactly the positive squares with at most $2D+1$ divisors. Let $r\ge1$ and let $C$ be a set of
more than $\tau(r)$ primes. If $Y+c^2+2cr$ and $Y+c^2-2cr$ are positive squares for every $c\in C$, their
square roots give a factorization of $cr$. Two primes of $C$ select the same divisor $d$ of $r$, and then
$d=1$ and $Y=r^2$ (Lemma~\ref{lem:graph}). The second
difference of $r^2$, $(r+6x)^2$ and $(r+12x)^2$ is $72x^2$, which defines squaring once, for every $x$, some $r$ makes
$r$, $r+6x$ and $r+12x$ have at most $|C|-1$ divisors and their shifts $r+6jx\pm c$ boundedly many. This \emph{supply
lemma} (Theorem~\ref{thm:supply}) is proved by an elementary sieve of Brun type with two cutoffs: the three main
translates are sieved up to a power $X^{\delta}$ with $\delta$ independent of $C$, and all translates up to a smaller
power of $X$.

\subsection*{Formalization}
We prove Theorems~A and~B in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib20} without any additional
hypotheses. The proofs include the elementary sieve and the form of the DPRM theorem used here.
For Theorem~C, we likewise prove without additional hypotheses that every $(+,\psi)$-equation
defines a computably enumerable set. For the converse and for undecidability, we take the Green--Tao
corollary as an explicit hypothesis (Section~\ref{sec:lean}).

\subsection*{Organization}
Section~\ref{sec:prelim} fixes notation. Section~\ref{sec:merge} reduces Theorem~A to an existential definition of
multiplication from linear equations and two tests with fixed constants. Section~\ref{sec:squares} defines squaring
from these tests, assuming the supply lemma, which Section~\ref{sec:supply} proves. Section~\ref{sec:proofs} proves
Theorems A and B. Sections~\ref{sec:psi}--\ref{sec:proofC} prove Theorem~C: Section~\ref{sec:psi} gives the tests for
$\sigma+\varphi$ and states the Green--Tao corollary, Sections~\ref{sec:tie} and~\ref{sec:square} prove the tie lemma
and build a squaring formula, Section~\ref{sec:gt} proves the prime pattern its completeness needs, and
Section~\ref{sec:proofC} concludes.
Section~\ref{sec:lean} describes the formalization and Section~\ref{sec:open} lists open problems.

\section{Preliminaries}\label{sec:prelim}

We write $\N=\{0,1,2,\dots\}$. A relation $R\subseteq\N^k$ is \emph{existentially definable} from a list of
predicates if there is a formula $\exists\bar y\,\varphi(\bar x,\bar y)$, with $\varphi$ a conjunction of linear
equations $x+y=z$, $x=c$ and instances of the predicates, which defines $R$. Inequalities $u\le v$ may be used, since
they are equivalent to $\exists k\,(u+k=v)$, and so may multiplication by constants.

\begin{theorem}[DPRM \cite{DPR61,Mat70,Davis73}]\label{thm:dprm}
Every computably enumerable set $W\subseteq\N$ is Diophantine. Consequently, if the graph of multiplication is
existentially definable from a list of predicates, then every computably enumerable set is existentially definable
from them, and solvability of finite systems of linear equations and instances of the predicates is undecidable.
\end{theorem}

The second part follows by writing a polynomial equation with nonnegative coefficients and introducing a new variable
for every partial sum and product.

\begin{lemma}\label{lem:parity}
For $n\ge1$, $\tau(n)$ is odd if and only if $n$ is a square.
\end{lemma}

\begin{proof}
The involution $d\mapsto n/d$ of the divisors of $n$ has a fixed point exactly when $n$ is a square, and then only
one.
\end{proof}

For $m\ge1$ let $\Omega(m)$ be the number of prime factors of $m$ counted with multiplicity. If
$m=p_1^{e_1}\cdots p_s^{e_s}$ then $\tau(m)=\prod(e_i+1)$ and $\tau(m^2)=\prod(2e_i+1)$, so
\begin{equation}\label{eq:omega}
\tau(m)\le2^{\Omega(m)},\qquad\tau(m^2)\le3^{\Omega(m)}.
\end{equation}

\section{From systems to one equation of depth one}\label{sec:merge}

A \emph{condition} is a pair of $(+,\tau)$-terms $(l,r)$, read as the equation $l=r$. It has \emph{deficit at most
$b$} if $r\le l+b$ under every assignment of the variables.

\begin{lemma}\label{lem:merge}
Let $b\in\N$. For conditions $(l_i,r_i)$, $1\le i\le k$, of deficit at most $b$, there are positive integers
$W_1,\dots,W_k$, depending only on $k$ and $b$, such that under every assignment
\[l_i=r_i\ \text{for all }i\iff\sum_{i=1}^k W_il_i=\sum_{i=1}^k W_ir_i .\]
\end{lemma}

\begin{proof}
We merge from the last condition backwards; the empty list is the equation $0=0$, with $T=0$. Suppose
$(l_2,r_2),\dots,(l_k,r_k)$ have been merged into $A=B$, where $B\le A+T$ under every assignment and $A=B$ exactly
when these conditions hold. Put $W=(b+1)T+1$ and merge $(l_1,r_1)$ into $Wl_1+(b+1)A=Wr_1+(b+1)B$. Write $f=l_1-r_1$
and $F=A-B$, so $f\ge-b$ and $F\ge-T$. Then $Wf+(b+1)F\ge-\bigl((b+1)^2T+b\bigr)$, which is the new value of $T$. If
$f>0$, then $Wf+(b+1)F\ge(b+1)T+1-(b+1)T=1$. If $f<0$, then $Wf+(b+1)F\equiv f\not\equiv0\pmod{b+1}$, since
$W\equiv1$ and $0<-f\le b$. Hence $Wf+(b+1)F=0$ exactly when $f=0$ and $F=0$.
\end{proof}

Lemma~\ref{lem:merge} also follows from Kannan's aggregation theorem (Theorem~2.1 of the memorandum \cite{Kan80}).
For $k,b>0$, apply it to the system $z_i=b$ with coefficient matrix $I_k$.
Substitute the nonnegative integers $z_i=l_i-r_i+b$ in the resulting weighted equation and cancel
$b\sum_i W_i$ from both sides. For $b=0$ all weights can be taken equal to $1$.

The merged equation has the same depth as the conditions. We use three kinds of condition of depth at most one.

\begin{lemma}\label{lem:pow2}
For every $n\ge1$, $\tau(2n)\ge\tau(n)+1$, with equality if and only if $n$ is a power of $2$.
\end{lemma}

\begin{proof}
Write $n=2^km$ with $m$ odd. Then $\tau(2n)-\tau(n)=(k+2)\tau(m)-(k+1)\tau(m)=\tau(m)$, and $\tau(m)\ge1$, with
equality exactly when $m=1$.
\end{proof}

\begin{lemma}[{\cite[Lemma~8.2]{Jon26}}]\label{lem:eqgadget}
For $a,b\in\N$, $a=b$ if and only if there is $c\in\N$ such that $a+c+1$, $b+c+1$ and $(a+c+1)+(b+c+1)$ are powers
of $2$.
\end{lemma}

\begin{proof}
Two powers of $2$ add up to a power of $2$ only when they are equal. Conversely, if $a=b$ take $c=2^{a+1}-a-1$.
\end{proof}

\begin{proposition}\label{prop:single}
Let $B,D\in\N$. There is a computable map which sends every finite system $S$ of formulas $x+y=z$, $x=c$,
$\tau(x)+y=B$ and $\tau(x)+2y=2D+1$ to a single $(+,\tau)$-equation $e_S$ of depth at most one, such that an
assignment satisfies $S$ if and only if it extends to a solution of $e_S$.
\end{proposition}

\begin{proof}
Give each linear formula $A=A'$ of $S$ a new variable $c$, and replace it by the three conditions
$\bigl(\tau(2N),\tau(N)+1\bigr)$ for $N=A+c+1$, $N=A'+c+1$ and $N=(A+c+1)+(A'+c+1)$; replace each test by the
condition $\bigl(\tau(x)+y,B\bigr)$ or $\bigl(\tau(x)+2y,2D+1\bigr)$. Since each $N$ is at least $1$, the conditions
for the linear formulas have deficit $0$ by Lemma~\ref{lem:pow2}, and by Lemmas~\ref{lem:pow2}
and~\ref{lem:eqgadget} they hold, for some values of the new variables, exactly when the linear formulas hold. The
tests have deficit at most $B$ and $2D+1$. Merge all the conditions by Lemma~\ref{lem:merge} with $b=B+2D+1$.
\end{proof}

By Theorem~\ref{thm:dprm} and Proposition~\ref{prop:single}, Theorem~A follows once, for some $B$ and $D$,
multiplication is existentially definable from linear equations and the two tests $\tau(x)+y=B$ and
$\tau(x)+2y=2D+1$. Since $2xy=(x+y)^2-x^2-y^2$, it is enough to define squaring.

\begin{remark}\label{rem:parity}
The parity test for squares, $\tau(x)=2m+1$, has unbounded deficit, since $m$ is unbounded, and
Lemma~\ref{lem:merge} does not apply to it. Its truncation $\tau(x)+2y=2D+1$ has deficit at most $2D+1$, but accepts
only the squares with at most $2D+1$ divisors. Sections~\ref{sec:squares} and~\ref{sec:supply} show that these
suffice.
\end{remark}

\section{Squares with few divisors}\label{sec:squares}

Fix $B,D\in\N$ and a set $C$ of $B+1$ primes. Let $Q_D(n)$ be the formula $\exists z\,(\tau(n)+2z=2D+1)$.

\begin{lemma}\label{lem:test}
$Q_D(n)$ holds if and only if $n$ is a positive square with $\tau(n)\le2D+1$.
\end{lemma}

\begin{proof}
Since $\tau(0)=0$ is even, this follows from Lemma~\ref{lem:parity}.
\end{proof}

For $r,Y\in\N$ let $G(r,Y)$ say that $r\ge1$, $\tau(r)\le B$, and for every $c\in C$
\[Q_D(Y+c^2+2cr),\qquad\text{and there is }V\text{ with }V+2cr=Y+c^2\text{ and }Q_D(V).\]
Since $C$ is fixed and $\tau(r)\le B$ is $\exists y\,(\tau(r)+y=B)$, the relation $G$ is existentially definable from
linear equations and the two tests $\tau(x)+y=B$ and $\tau(x)+2y=2D+1$.

\begin{lemma}\label{lem:graph}
If $G(r,Y)$, then $Y=r^2$.
\end{lemma}

\begin{proof}
Fix $c\in C$. By Lemma~\ref{lem:test} there are integers $u,v\ge1$ with $u^2=Y+c^2+2cr$ and $v^2=Y+c^2-2cr$. Since
$u^2-v^2=4cr>0$, the integers $u>v$ have the same parity, and $m=(u-v)/2$, $m'=(u+v)/2$ satisfy $mm'=cr$ and
$m^2+m'^2=Y+c^2$. The prime $c$ divides $m$ or $m'$, so in some order these factors are $cd$ and $e$ with $de=r$, and
\[(cd)^2+e^2=Y+c^2.\]
So every $c\in C$ selects a divisor $d$ of $r$, and $e=r/d$. Since $|C|>B\ge\tau(r)$, two primes $c\ne c'$ select the
same $d$ and $e$. Subtracting the two equations gives $(c^2-c'^2)(d^2-1)=0$, so $d=1$, $e=r$ and $Y=r^2$.
\end{proof}

Call $r$ \emph{good} if $r>\max C$, $\tau(r)\le B$, and $\tau\bigl((r+c)^2\bigr)\le2D+1$ and
$\tau\bigl((r-c)^2\bigr)\le2D+1$ for every $c\in C$. If $r$ is good, then $G(r,r^2)$ holds, with
$Y+c^2\pm2cr=(r\pm c)^2$ and $V=(r-c)^2>0$. We say that the \emph{supply lemma holds for $(C,D)$} if for every
$x\in\N$ there is $r$ such that $r$, $r+6x$ and $r+12x$ are good.

\begin{theorem}\label{thm:sqtau}
Suppose that the supply lemma holds for $(C,D)$. Then
\[s=x^2\iff\exists r,A,F,E\ \bigl(G(r,A)\wedge G(r+6x,F)\wedge G(r+12x,E)\wedge A+E=2F+72s\bigr).\]
In particular, squaring is existentially definable from linear equations and the tests $\tau(x)+y=B$ and
$\tau(x)+2y=2D+1$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:graph}, the right side gives $A=r^2$, $F=(r+6x)^2$ and $E=(r+12x)^2$, and
$A+E-2F=72x^2$, so $s=x^2$. Conversely, if $s=x^2$, take $r$ from the supply lemma and $A$, $F$, $E$ the three
squares.
\end{proof}

\section{The supply lemma}\label{sec:supply}

\begin{theorem}\label{thm:supply}
There are a finite set $C$ of primes and $D\in\N$ such that, with $B=|C|-1$, the supply lemma holds for $(C,D)$.
\end{theorem}

We use the Brun--Hooley sieve in the form of Ford and Halberstam \cite[(4)--(5)]{FH00}.
Their product inequality and truncation estimate give the weight $W$ in Proposition~\ref{prop:sieve}.
The larger cutoff for the three main translates lets us fix $B$ before choosing $C$.

For $t\ge1$ let $\mathcal B_t$ be the set of primes in
$\bigl(2^{2^{t-1}},2^{2^t}\bigr]$, a \emph{band}. For a finite set $S$ of primes, weights $w_p\in[0,1]$ and $l\in\N$
put
\[P_l(S,w)=\sum_{\substack{T\subseteq S\\|T|\le l}}(-1)^{|T|}\prod_{p\in T}w_p,\qquad
e_l(S,w)=\sum_{\substack{T\subseteq S\\|T|=l}}\prod_{p\in T}w_p .\]

\begin{lemma}\label{lem:cheb}
For every $t\ge1$, $\sum_{p\in\mathcal B_t}1/p\le4$.
\end{lemma}

\begin{proof}
For $m\ge1$, the primes in $(2^m,2^{m+1}]$ divide $\binom{2^{m+1}}{2^m}<2^{2^{m+1}}$, so there are fewer than
$2^{m+1}/m$ of them, and their reciprocals sum to less than $2/m$. The band $\mathcal B_t$ is covered by these
intervals for $2^{t-1}\le m<2^t$, which gives at most $2^{t-1}$ terms, each less than $2/2^{t-1}$.
\end{proof}

\begin{lemma}[Bonferroni]\label{lem:bonf}
For every $l\in\N$,
\[e_l(S,w)\le\frac1{l!}\Bigl(\sum_{p\in S}w_p\Bigr)^l,\]
and if $l$ is even, then
\[\prod_{p\in S}(1-w_p)\le P_l(S,w)\le\prod_{p\in S}(1-w_p)+e_{l+1}(S,w).\]
\end{lemma}

\begin{proof}
The first inequality holds since every product of $l$ distinct weights occurs $l!$ times in the expansion of
$(\sum w_p)^l$. The other two are between functions that are affine in each $w_p$, so it suffices to
check them when every $w_p$ is $0$ or $1$. If $t$ of the weights are $1$, the product is $[t=0]$, $e_{l+1}=\binom
t{l+1}$, and $P_l=\sum_{i\le l}(-1)^i\binom ti$, which is $1$ if $t=0$ and $\binom{t-1}l$ if $t\ge1$. Since
$\binom{t-1}l\le\binom t{l+1}$ for $t\ge1$, both hold.
\end{proof}

\begin{lemma}\label{lem:count}
Let $Q\ge1$, $R_0\subseteq\{0,\dots,Q-1\}$, and let $T$ be a finite set of primes not dividing $Q$, with sets
$F_p\subseteq\{0,\dots,p-1\}$ for $p\in T$. For every interval $I$ of $\ell$ consecutive integers, the number of
$r\in I$ with $r\bmod Q\in R_0$ and $r\bmod p\in F_p$ for all $p\in T$ differs from
$\ell\,(|R_0|/Q)\prod_{p\in T}|F_p|/p$ by at most $|R_0|\prod_{p\in T}|F_p|$.
\end{lemma}

\begin{proof}
The condition has period $Q'=Q\prod_{p\in T}p$, and by the Chinese remainder theorem it holds for exactly
$n_0=|R_0|\prod|F_p|$ residues modulo $Q'$. If $\ell=qQ'+s$ with $0\le s<Q'$, the count lies in $[qn_0,(q+1)n_0]$,
and so does $\ell n_0/Q'$.
\end{proof}

The \emph{shifts} below are integers $h$; the corresponding \emph{translates} of $r$ are the numbers $r+h$.

\begin{proposition}\label{prop:sieve}
Let $k\ge3$ and $P\ge2k$. Let $Q\ge1$ have no prime factor above $P$, let $R_0\subseteq\{0,\dots,Q-1\}$ be
nonempty, and let $H_0\subseteq H$ be sets of shifts with $|H_0|\le3$ and $|H|\le k$. Let $L_3$ and $L$ be even
integers with $L_3\ge24$, $L\ge8k$ and
\[e^{24}\,\frac{12^{L_3+1}}{(L_3+1)!}\le\frac18,\qquad e^{8k}\,\frac{(4k)^{L+1}}{(L+1)!}\le\frac18,\]
and let $a,J\ge1$ with $2^a\ge32(L_3+3)$ and $2^J\ge32(L+3)$. Let $N\in\N$ satisfy
\[2Q\,(J+N+1)\,e^{8k(J+N)}<2^{2^{a+J+N-1}},\]
and put $X=2^{2^{a+J+N}}$. Then there is $r$ with $X\le r<2X$ and $r\bmod Q\in R_0$ such that no prime
$p\in\bigl(P,2^{2^{J+N}}\bigr]$ divides $r+h$ for $h\in H_0$, and no prime $p\in\bigl(P,2^{2^N}\bigr]$ divides $r+h$ for
$h\in H$.
\end{proposition}

So the three shifts in $H_0$ are sieved up to $X^{2^{-a}}$, where $a$ depends only on $L_3$, and all shifts up to the
smaller power $X^{2^{-a-J}}$.

\begin{proof}
Put $n_b=J+N$. For $0\le j<n_b$, the band of \emph{depth} $j$ is $S_j=\{p\in\mathcal B_{n_b-j}:p>P\}$, which lies in
$[1,z_j]$ with $z_j=2^{2^{n_b-j}}$; the bands are disjoint, and since $P>2$ their union is the set of primes in
$\bigl(P,2^{2^{n_b}}\bigr]$. The bands of depth at least $J$ cover the primes in $\bigl(P,2^{2^N}\bigr]$. For $p$ in
a band let $F_p$ be the set of residues $\rho$ modulo $p$ with $p\mid\rho+h$ for some $h\in H$ if $p\le2^{2^N}$, and for
some $h\in H_0$ otherwise. Let $m_j=3$ for $j<J$ and $m_j=k$ for $j\ge J$, so that $|F_p|\le m_j$ on $S_j$, and put
$u_p=|F_p|/p\le m_j/p\le1/2$. Let $l_j=L_3+2j$ for $j<J$ and $l_j=L+2(j-J)$ for $j\ge J$; these are even.

For an integer $r$ let $\beta_p(r)=1$ if $r\bmod p\in F_p$ and $\beta_p(r)=0$ otherwise, and put
\[I_j=\prod_{p\in S_j}(1-\beta_p),\qquad U_j=P_{l_j}(S_j,\beta),\qquad E_j=e_{l_j+1}(S_j,\beta).\]
By Lemma~\ref{lem:bonf}, $0\le I_j\le U_j\le I_j+E_j$. Writing $\prod_jU_j-\prod_jI_j$ as the telescoping sum
$\sum_j\bigl(\prod_{i<j}I_i\bigr)(U_j-I_j)\bigl(\prod_{i>j}U_i\bigr)$ gives the pointwise bound
\[\prod_jI_j\ \ge\ W:=\prod_jU_j-\sum_jE_j\prod_{i\ne j}U_i .\]

Sum $W(r)$ over the integers $r\in[X,2X)$ with $r\bmod Q\in R_0$. Each of the $n_b+1$ products in $W$ is a product
over $j$ of sums $\sum_{T}\gamma_j(T)\prod_{p\in T}\beta_p(r)$ over the sets $T\subseteq S_j$ with $|T|\le l_j+1$,
with coefficients $|\gamma_j(T)|\le1$. Expanding, it is a sum over tuples $(T_j)_j$, with a coefficient of modulus at
most $1$, of the indicator that $r\bmod p\in F_p$ for all $p\in\bigcup_jT_j$. These primes exceed $P$, so they do not
divide $Q$, and Lemma~\ref{lem:count} applies to each tuple. The main terms recombine into the same products with
$\beta_p$ replaced by $u_p$. Writing $P_j=P_{l_j}(S_j,u)$ and $e_j=e_{l_j+1}(S_j,u)$, we get
\begin{equation}\label{eq:sieve}
\sum_rW(r)\ \ge\ X\,\frac{|R_0|}{Q}\Bigl(\prod_jP_j-\sum_je_j\prod_{i\ne j}P_i\Bigr)
-(n_b+1)\,|R_0|\prod_j\sum_{\substack{T\subseteq S_j\\|T|\le l_j+1}}\prod_{p\in T}|F_p| .
\end{equation}

\emph{Main term.} By Lemma~\ref{lem:cheb}, $\sum_{p\in S_j}u_p\le4m_j$. Since $1-y\ge e^{-2y}$ for $0\le y\le1/2$,
Lemma~\ref{lem:bonf} gives $P_j\ge\prod_{p\in S_j}(1-u_p)\ge e^{-8m_j}$ and $e_j\le(4m_j)^{l_j+1}/(l_j+1)!\le
\varepsilon_jP_j$, with $\varepsilon_j=e^{8m_j}(4m_j)^{l_j+1}/(l_j+1)!$. If $n\ge2y>0$, then
$y^{n+3}/(n+3)!\le\frac12\,y^{n+1}/(n+1)!$; with $y=12$ and $y=4k$, the hypotheses on $L_3$ and $L$ give
$\sum_{j<J}\varepsilon_j\le\frac14$ and $\sum_{j\ge J}\varepsilon_j\le\frac14$. Hence the bracket in~\eqref{eq:sieve}
is at least $(1-\sum_j\varepsilon_j)\prod_jP_j\ge\frac12e^{-8kn_b}$.

\emph{Error term.} A set $T\subseteq S_j\subseteq[1,z_j]$ with $|T|\le l_j+1$ can be chosen in at most
$(z_j+1)^{l_j+1}\le z_j^{2(l_j+1)}$ ways, and $\prod_{p\in T}|F_p|\le z_j^{l_j+1}$, so the product over $j$
in~\eqref{eq:sieve} is at most $2^{3\Sigma}$ with $\Sigma=\sum_j2^{n_b-j}(l_j+1)$. Since
$\sum_{i\ge0}2^{-i}(c+2i)=2c+4$,
\[\Sigma\le2^{J+N+1}(L_3+3)+2^{N+1}(L+3)\le2^{a+J+N}\Bigl(\frac1{16}+\frac1{32}\Bigr),\]
so the error term is at most $(n_b+1)|R_0|X^{3/8}$.

Hence $\sum_rW(r)\ge|R_0|X^{3/8}\bigl(X^{5/8}e^{-8kn_b}/(2Q)-(n_b+1)\bigr)>0$ by the hypothesis on $N$, since
$X^{1/2}=2^{2^{a+J+N-1}}$. So some $r$ in the range has $W(r)>0$, hence $\prod_jI_j(r)=1$, which is the claim.
\end{proof}

\begin{lemma}\label{lem:base}
Let $x\in\N$, let $H_0=\{0,6x,12x\}$, and let $H\supseteq H_0$ be a finite set of shifts with $|H|<2^{L_0-1}$, where
$L_0\ge1$. For every prime $p$ there is a residue $\rho$ modulo $p^{L_0}$ such that $p\nmid\rho+h$ for $h\in H_0$ and
$p^{L_0}\nmid\rho+h$ for $h\in H$.
\end{lemma}

\begin{proof}
For $p=2,3$ every $h\in H_0$ is divisible by $p$, and $\rho_0=1$ satisfies $p\nmid\rho_0+h$; for $p\ge5$ the three
shifts exclude at most three residues modulo $p$, so some $\rho_0$ remains. Of the $p^{L_0-1}\ge2^{L_0-1}$ lifts of $\rho_0$ modulo $p^{L_0}$,
each $h\in H$ excludes at most one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:supply}]
Choose the constants in this order. Since $y^n/n!\to0$, there are even integers $L_3\ge24$ with
$e^{24}12^{L_3+1}/(L_3+1)!\le\frac18$; fix one, and put $a=32(L_3+3)$ and $B=2^{2^{a+1}}$. Let $C$ be any set of
$B+1$ primes, and put $k=3+6|C|$. Fix an even $L\ge8k$ with $e^{8k}(4k)^{L+1}/(L+1)!\le\frac18$, and put
$J=32(L+3)$, $P=2k$, $L_0=k+1$ and
\[D=3^{Pk+2^{a+J+1}}.\]
The choice of $a$, and hence of $B$, does not depend on $C$, so $C$, and hence $k$, can be chosen after $B$.

Fix $x$. Let $H_0=\{0,6x,12x\}$ and $H=H_0\cup\{h\pm c:h\in H_0,\ c\in C\}$, so $|H|\le k<2^{L_0-1}$. For each prime
$p\le P$ take $\rho_p$ from Lemma~\ref{lem:base}, let $Q=\prod_{p\le P}p^{L_0}$, and let $R_0$ consist of the residue
modulo $Q$ that is $\rho_p$ modulo $p^{L_0}$ for every $p\le P$. Since $2^{2^N}$ eventually exceeds
$2Q(J+N+1)e^{8k(J+N)}$, we can choose $N\ge12x+\sum_{c\in C}c+4$ satisfying the hypothesis of
Proposition~\ref{prop:sieve}. Let $r$ be the number it gives, put $n=a+J+N$, and note that $X=2^{2^n}>n\ge N$.

Let $j\in\{0,1,2\}$ and $m=r+6jx$. Then $c<X\le m$ for $c\in C$, and $m+c<3X\le X^2=2^{2^{n+1}}$. No prime $p\le P$
divides $m$, by the choice of $\rho_p$, and no prime in $\bigl(P,2^{2^{J+N}}\bigr]$ does, by the sieve. So every prime
factor of $m$ exceeds $2^{2^{J+N}}$, and $2^{2^{J+N}\Omega(m)}\le m<2^{2^{n+1}}$ gives $\Omega(m)<2^{a+1}$; by
\eqref{eq:omega}, $\tau(m)<B$. For $c\in C$, each of $t=m\pm c$ is a translate $r+h$ with $h\in H$. For $p\le P$,
$p^{L_0}\nmid t$, so $t$ has at most $Pk$ prime factors up to $P$, counted with multiplicity. It has none in
$\bigl(P,2^{2^N}\bigr]$, and fewer than $2^{n+1-N}=2^{a+J+1}$ above $2^{2^N}$. So $\Omega(t)\le Pk+2^{a+J+1}$, and
$\tau(t^2)\le D$ by~\eqref{eq:omega}. Hence $r$, $r+6x$ and $r+12x$ are good.
\end{proof}

\begin{remark}
The constants are very large, and no attempt has been made to reduce them. Only their existence is used.
\end{remark}

\section{Proofs of Theorems A and B}\label{sec:proofs}

\begin{proof}[Proof of Theorem A]
Take $C$, $B$ and $D$ from Theorem~\ref{thm:supply}. By Theorem~\ref{thm:sqtau}, squaring, and hence multiplication,
is existentially definable from linear equations and the tests $\tau(x)+y=B$ and $\tau(x)+2y=2D+1$. By
Theorem~\ref{thm:dprm}, every computably enumerable set is defined by a finite system of such formulas with one
variable as a parameter, and solvability of such systems is undecidable. Proposition~\ref{prop:single} turns each
system into one equation of depth at most one, computably and preserving solvability, also with the parameter kept.
\end{proof}

\begin{proof}[Proof of Theorem B]
The value of a $(+,\tau)$-term depends only on the finitely many variables occurring in it, and is a primitive
recursive function of their values, since $\tau(n)$ is the number of $1\le i\le n$ with $i\mid n$. So $e(a,\bar y)$ is
solvable exactly when some finite list of values of $\bar y$ satisfies it, and a search through all such lists halts
exactly for these $a$. The second statement follows with Theorem~A.
\end{proof}

\section{The function \texorpdfstring{$\sigma+\varphi$}{sigma + phi}}\label{sec:psi}

Let $\psi=\sigma+\varphi$ and $E(n)=\psi(n)-2n$. We write $\PSq$ for the set of squares of primes and $\Semi$ for the
set of numbers with exactly four divisors. The proof of Theorem~A does not carry over to $\psi$, since it uses the
parity of $\tau$ (see Section~\ref{sec:open}). Theorem~C is proved by a different squaring formula, built on the tie
lemma of Section~\ref{sec:tie}.

The values $E(p^2)=1$ and $E(pq)=2$, for distinct primes $p,q$, appear in Puzzle~76 of \emph{Prime Puzzles}
\cite{MR99} and in \cite{Hurt15}. The characterizations in Lemma~\ref{lem:psilevels} are stated in
\cite{A051709}, by T.~D.~Noe (2002) for $E(n)\in\{0,2\}$ and by J.~Song (2021) for $E(n)=1$. We include a proof.
The Lean proof uses Firoozbakht's identity \cite{Fir15}
\[E(n)=\sum_{\substack{d\mid n\\d<n}}(d-\varphi(d))\qquad(n\ge1).\]

\begin{lemma}\label{lem:psilevels}
For every $n\in\N$, $E(n)\ge0$. Moreover $E(n)=1$ if and only if $n\in\PSq$, and $E(n)=2$ if and only if $n=pq$ for
distinct primes $p,q$.
\end{lemma}

\begin{proof}
We have $E(0)=E(1)=0$. For a prime power, $\sigma(p^k)=(p^{k+1}-1)/(p-1)$ and $\varphi(p^k)=p^k-p^{k-1}$, so
$E(p^k)=(p^{k-1}-1)/(p-1)$, which is $0$, $1$ or at least $p+1$ according as $k=1$, $k=2$ or $k\ge3$. Let $n$ have
distinct prime factors $p_1<\dots<p_s$ with $s\ge2$. Then $\sigma(n)\ge n\prod_i(1+1/p_i)$, with equality exactly when
$n$ is squarefree, and $\varphi(n)=n\prod_i(1-1/p_i)$. Expanding the two products, the terms of odd degree cancel and
$E(n)\ge 2n\,e_2$, where $e_2$ is the second elementary symmetric function of the $1/p_i$; so
$E(n)\ge 2n/(p_1p_2)\ge2$, with equality exactly when $n=p_1p_2$.
\end{proof}

Applying the power-of-two test of \cite[Lemma~8.1]{Jon26} at $2n$ lets us cancel the totient terms.

\begin{lemma}\label{lem:psipow2}
For every $n\ge1$, $\psi(4n)\ge2\psi(2n)+1$, with equality if and only if $n$ is a power of $2$.
\end{lemma}

\begin{proof}
Since $2n$ is even, $\varphi(4n)=2\varphi(2n)$. Write $2n=2^km$ with $k\ge1$ and $m$ odd. Then
$\sigma(4n)-2\sigma(2n)=\bigl((2^{k+2}-1)-2(2^{k+1}-1)\bigr)\sigma(m)=\sigma(m)$, so
$\psi(4n)-2\psi(2n)=\sigma(m)\ge1$, with equality exactly when $m=1$.
\end{proof}

\begin{proposition}\label{prop:psisingle}
There is a computable map which sends every finite system $S$ of formulas $x+y=z$, $x=c$, $\psi(x)=2x+1$ and
$\psi(x)=2x+2$ to a single $(+,\psi)$-equation $e_S$ of depth at most one, such that an assignment satisfies $S$ if
and only if it extends to a solution of $e_S$.
\end{proposition}

\begin{proof}
As for Proposition~\ref{prop:single}, with the conditions $\bigl(\psi(4N),2\psi(2N)+1\bigr)$ for the three numbers
$N\ge1$ of each linear formula, which have deficit $0$ by Lemma~\ref{lem:psipow2}, and the conditions
$\bigl(\psi(x),2x+1\bigr)$ and $\bigl(\psi(x),2x+2\bigr)$, which have deficit at most $2$ by
Lemma~\ref{lem:psilevels}. Merge them by Lemma~\ref{lem:merge} with $b=2$ (the formalization uses $b=4$).
\end{proof}

Completeness of the squaring formula of Section~\ref{sec:square} needs primes in a linear pattern, which we take from the following theorem.

\begin{theorem}[Green--Tao {\cite[Corollary~1.9]{GT10}}; \cite{GT12,GTZ12}]\label{thm:gt}
Let $f_i(n)=b_i+L_i\cdot n$ $(1\le i\le t)$ be affine-linear forms on $\Z^d$ with integer coefficients, whose linear
parts $L_i$ are nonzero and pairwise linearly independent. Let $\mathcal K\subseteq\R^d$ be an open convex cone. Suppose that
for every prime $p$ there is $n\in\Z^d$ with $p\nmid f_i(n)$ for all $i$, and that there is $n\in\mathcal K\cap\Z^d$ with
$L_i\cdot n>0$ for all $i$. Then there are infinitely many $n\in\mathcal K\cap\Z^d$ such that every $f_i(n)$ is a positive prime.
\end{theorem}

In \cite{GT10} the hypothesis on the linear parts is finite complexity, which by \cite[Lemma~1.6]{GT10} is equivalent
to pairwise linear independence. We use the theorem only for cones $\{x:A_j\cdot x>0\text{ for all }j\}$ cut out by
finitely many integer vectors $A_j$.

\section{The tie lemma}\label{sec:tie}

Fix integers $0<c_1<c_2<c_3$ and $K_1,K_2\ge1$, and put $K=K_1+c_3^2K_2$ and $M=\max(K^3,4Kc_3^4)$.

\begin{lemma}[tie lemma]\label{lem:tie}
Let $N\in\Semi$ and $R,Y\in\N$ with $R\le K_1N$, $Y\le K_2N$ and $N>M$. Suppose that for $i=1,2,3$ the numbers
\[U_i=R+c_i^2Y+2c_iN,\qquad V_i=R+c_i^2Y-2c_iN\]
are squares. Then $N=\gamma\delta$ for distinct primes $\gamma,\delta$, and $\{R,Y\}=\{\gamma^2,\delta^2\}$.
\end{lemma}

\begin{proof}
Write $U_i=u_i^2$ and $V_i=v_i^2$. Since $U_i-V_i=4c_iN>0$, the integers $u_i>v_i$ have the same parity, and
$m=(u_i-v_i)/2$, $m'=(u_i+v_i)/2$ are positive integers with
\[mm'=c_iN,\qquad m^2+m'^2=R+c_i^2Y=:T_i\le KN.\]
If $N=p^3$, then $p>K>c_3$, so one of $m,m'$ is divisible by $p^2$ and $T_i\ge p^4>Kp^3$; this is excluded. So
$N=\gamma\delta$ with primes $\gamma<\delta$. The prime $\delta$ divides $m$ or $m'$, so $\delta^2\le T_i\le K\gamma\delta$; hence
$\delta\le K\gamma$ and $\gamma^2\ge N/K>4c_3^4$. In particular $\gamma,\delta>c_3$, so neither divides $c_i$. If $\gamma\delta$
divided $m$ or $m'$, then $T_i\ge N^2>KN$. So one of $m,m'$ is $e_i\gamma$ and the other is $e_i'\delta$ with
$e_ie_i'=c_i$, and
\[T_i=a_i\gamma^2+b_i\delta^2,\qquad a_i=e_i^2,\quad b_i=e_i'^2.\]
Put $\lambda=(c_3^2-c_2^2,\,c_1^2-c_3^2,\,c_2^2-c_1^2)$. Then $\sum\lambda_i=\sum\lambda_ic_i^2=0$, so
$(\sum\lambda_ia_i)\gamma^2+(\sum\lambda_ib_i)\delta^2=0$. If the two coefficients were not both zero, both would be
nonzero, and $\gamma^2$ would divide $|\sum\lambda_ib_i|\le3c_3^4$, which is impossible. So both vanish, and
$a_i=\alpha+\alpha'c_i^2$, $b_i=\mu+\mu'c_i^2$ for rational constants. Then
$(\alpha+\alpha't)(\mu+\mu't)=t$ at the three values $t=c_i^2$, hence identically, so $\alpha\mu=0$,
$\alpha'\mu'=0$ and $\alpha\mu'+\alpha'\mu=1$. Either $b_i=e^2$ is constant and $a_i=c_i^2/e^2$, which gives
$R=e^2\delta^2$ and $Y=\gamma^2/e^2$, or the same holds with $\gamma$ and $\delta$ exchanged. Since $Y$ is an integer and
$e\mid c_i<\gamma$, we get $e=1$.
\end{proof}

\begin{corollary}\label{cor:tie}
If several triples $(N_j,R_j,Y)$ with a common $Y$ satisfy the hypotheses of Lemma~\ref{lem:tie}, then $Y=\beta^2$ for
a prime $\beta$, and $N_j=r_j\beta$, $R_j=r_j^2$ for primes $r_j\ne\beta$. Conversely, if $r,\beta$ are distinct primes
and $c_i\beta-r$, $c_i\beta+r$ are primes for $i=1,2,3$, then for the triple $(r\beta,r^2,\beta^2)$ we have
$U_i=(c_i\beta+r)^2$ and $V_i=(c_i\beta-r)^2$.
\end{corollary}

So the tie lemma certifies a square $r^2$ by a product $r\beta$, using only the tests $E(x)=1$ and $E(x)=2$; no number
is tied to its own square.

\section{A squaring formula}\label{sec:square}

A number $h$ is represented by $\hat H=h\beta$, where $\beta$ is the unknown prime of Corollary~\ref{cor:tie}, and
squares appear as the $R$-components of ties. A \emph{tie} is a triple $(N,R,Y)$ with $E(N)=2$, $R\le K_1N$, $Y\le K_2N$ and
$E(U_i)=E(V_i)=1$ for $i=1,2,3$, as in Lemma~\ref{lem:tie}; by Lemma~\ref{lem:psilevels} it is existentially definable
from linear equations and the tests $\psi(x)=2x+1$ and $\psi(x)=2x+2$.

\begin{lemma}\label{lem:block}
Let $Y>K_2M$, and let $(N_j,R_j,Y)$, $1\le j\le5$, be ties with
\[N_3=N_1+N_2+3\hat H,\qquad N_4+N_2=N_1+\hat H,\qquad N_5=N_1+2N_2+2\hat H .\]
Then $Y=\beta^2$ for a prime $\beta$, $\hat H=h\beta$ for an integer $h$, and $R_1+4R_2+R_3-R_4-R_5=4h^2$.
\end{lemma}

\begin{proof}
Since $Y\le K_2N_j$, every $N_j$ exceeds $M$. By Corollary~\ref{cor:tie}, $N_j=r_j\beta$ and $R_j=r_j^2$. The linear
equations give $\hat H=h\beta$ with $h=r_4+r_2-r_1$, and $r_3=r_1+r_2+3h$, $r_4=r_1-r_2+h$, $r_5=r_1+2r_2+2h$. With
$u=r_1$ and $v=r_2$, the identity
\[u^2+4v^2+(u+v+3h)^2-(u-v+h)^2-(u+2v+2h)^2=4h^2\]
gives the claim.
\end{proof}

We call five ties as in Lemma~\ref{lem:block} a \emph{block} for $\hat H$ with \emph{output}
$R_1+4R_2+R_3-R_4-R_5$.

\begin{theorem}\label{thm:sq}
Let $\Phi(x,s)$ be the formula: there are $Y>K_2M$, $I$, $X$, $S$ and $S'$ such that there are blocks, all with this
$Y$, for $I$ with output $4$, for $6X+I$ with output $S$ and for $6X+7I$ with output $S'$, and
\[288x+S+192=S',\qquad 864s+S'=7S+168.\]
Then $\Phi(x,s)$ implies $s=x^2$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:block}, $Y=\beta^2$ for a prime $\beta$, and the first block has $4h^2=4$, so $I=\beta$. The second
block shows that $6X+\beta$ is a multiple of $\beta$; since $\beta^2=Y>K_2M>36$, we have $\beta>3$, so $\beta\nmid6$ and
$X=x'\beta$. Then $S=4(6x'+1)^2$ and $S'=4(6x'+7)^2$, so $S'-S=288x'+192$ and $x=x'$. Finally $7S-S'+168=864x^2$.
\end{proof}

For completeness we need primes in a pattern.

\begin{definition}\label{def:pattern}
Let $\beta$ be a prime and $h\in\N$. Primes $u,v$ form a \emph{block of primes} for $(\beta,h)$ if each of the five
numbers
\[r\in\{u,\ v,\ u+v+3h,\ u-v+h,\ u+2v+2h\}\]
is a prime different from $\beta$ with $r\le K_1\beta$ and $\beta\le K_2r$, and for each such $r$ the numbers
$c_i\beta+r$ and $c_i\beta-r$ $(i=1,2,3)$ are primes. The \emph{prime pattern} holds if for every $x\in\N$ there is a
prime $\beta$ with $\beta^2>K_2M$ and blocks of primes for $(\beta,1)$, $(\beta,6x+1)$ and $(\beta,6x+7)$.
\end{definition}

\begin{proposition}\label{prop:sqcomplete}
If the prime pattern holds, then $\Phi(x,x^2)$ holds for every $x$, so $\Phi$ defines the graph of squaring.
\end{proposition}

\begin{proof}
Put $Y=\beta^2$, $I=\beta$ and $X=x\beta$. For a block of primes for $(\beta,h)$, take $N_j=r_j\beta$ and $R_j=r_j^2$
for the five numbers $r_j$ in the order listed. These are ties by Corollary~\ref{cor:tie} and Lemma~\ref{lem:psilevels},
the linear equations of Lemma~\ref{lem:block} hold for $\hat H=h\beta$, and the output is $4h^2$. With $h=1$, $6x+1$ and
$6x+7$ this gives the outputs $4$, $S=4(6x+1)^2$ and $S'=4(6x+7)^2$, which satisfy the two equations of
Theorem~\ref{thm:sq} with $s=x^2$.
\end{proof}

\section{The prime pattern}\label{sec:gt}

\begin{proposition}\label{prop:pattern}
Let $P=2\cdot3\cdot5\cdot7\cdot11\cdot13\cdot17\cdot19\cdot23$. The prime pattern holds for $(c_1,c_2,c_3)=(P,2P,3P)$,
$K_1=10$ and $K_2=1$.
\end{proposition}

\begin{proof}
Fix $x$ and put $h_1=1$, $h_2=6x+1$, $h_3=6x+7$; each $h_b$ is congruent to $1$ modulo $6$. Take variables $\beta$ and
$u_b,v_b$ for $b=1,2,3$, and the affine-linear forms $\beta$ and, for each block $b$ and each of its five numbers $r$,
the forms $r$ and $c_i\beta\pm r$. These are $1+3\cdot5\cdot7=106$ forms in seven variables. Their linear parts are
pairwise linearly independent: forms from different blocks involve disjoint sets of the variables $u_b,v_b$; within a
block the five numbers $r$ have pairwise non-proportional linear parts in $(u_b,v_b)$; and for a fixed $r$ the forms
$r$ and $c_i\beta\pm r$ have coefficient pairs $(0,1)$ and $(c_i,\pm1)$ on $(\beta,r)$, which are pairwise
non-proportional because the $c_i$ are distinct and positive. Let $\mathcal K$ be the open cone
\[\beta>0,\qquad \beta<v_b<2\beta,\qquad 4\beta<u_b<5\beta\qquad(b=1,2,3).\]
At the point $\beta=2$, $u_b=9$, $v_b=3$ of $\mathcal K$ every linear part is positive.

\emph{Local conditions.} Let $p$ be a prime, and take $\beta\equiv1\pmod p$. For $p=2,3$ take $u_b\equiv v_b\equiv1$;
since $h_b\equiv1\pmod6$, every form is then prime to $p$. For $5\le p\le23$ we have $c_i\equiv0$, so every form other
than $\beta$ is $\equiv\pm r$; take $v_b\equiv1$, which leaves four residues of $u_b$ to avoid. For $p\ge29$, choose
$v_b$ outside at most seven residues and then $u_b$ outside at most $28$.

By Theorem~\ref{thm:gt} there are infinitely many points of $\mathcal K\cap\Z^7$ at which all $106$ forms are prime, and hence
such points with $\beta$ arbitrarily large. Take one with $\beta\ge2\max_bh_b$ and $\beta^2>K_2M$. In $\mathcal K$ every number
$r$ satisfies $\beta<r<5\beta+4\beta+2h_b\le10\beta$, so $r\ne\beta$, $r\le K_1\beta$, $\beta\le K_2r$ and $r<c_i\beta$.
\end{proof}

\section{Proof of Theorem C}\label{sec:proofC}

\begin{proof}[Proof of Theorem C]
By Propositions~\ref{prop:pattern} and~\ref{prop:sqcomplete} and Theorem~\ref{thm:sq}, squaring, and hence
multiplication, is existentially definable from linear equations and the tests $\psi(x)=2x+1$ and $\psi(x)=2x+2$. As
in the proof of Theorem~A, Theorem~\ref{thm:dprm} and Proposition~\ref{prop:psisingle} give Theorem~A for $\psi$. For
Theorem~B, $\sigma(n)$ is the sum of the $1\le i\le n$ with $i\mid n$ and $\varphi(n)$ the number of $1\le i\le n$ with
$\gcd(i,n)=1$, so $\psi$ is primitive recursive and the proof of Theorem~B applies.
\end{proof}

\section{Formalization}\label{sec:lean}

Theorems A, B and C are formalized in Lean~4 (version 4.34.1) with Mathlib, in release \texttt{v1.0} of the
repository
\[\text{\url{https://github.com/davidrjones77/tau-depth-one-undecidable}}.\]
Theorems~A and~B are proved with no hypotheses.
Theorem~\ref{thm:gt} is not formalized: the development states it, for cones cut out by finitely many strict integer
inequalities, as the proposition \lean{GreenTaoCor}. The first statement of Theorem~B for $\psi$ (every equation defines a
computably enumerable set) is proved without it; the rest of Theorem~C is proved under this hypothesis. Apart from it the
development contains no unproved statements, and every main theorem depends only on the three standard axioms of
Lean's logic (propositional extensionality, the axiom of choice and quotient soundness). Table~\ref{tab:lean} lists
the main statements; all are in the namespace \lean{TauDepthOne} except the DPRM theorem. The formal merges use
larger deficit bounds than the text ($b=B+2D+5$ for $\tau$ and $b=4$ for $\psi$), which changes only the weights.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}@{}}
\toprule
Lean name & Content \\
\midrule
\lean{DPRM.re\_dioph}, \lean{DPRM.hilbert\_tenth} & Theorem \ref{thm:dprm} (unary form)\\
\lean{exists\_param\_re}, \lean{undecidable\_of\_mulDef} & Theorem \ref{thm:dprm}, second part\\
\lean{odd\_card\_divisors\_iff}, \lean{test\_iff} & Lemmas \ref{lem:parity} and \ref{lem:test}\\
\lean{combine\_correct}; \lean{wmerge\_eq\_iff} & Lemma \ref{lem:merge}; the case $b=4$, used for Theorem C\\
\lean{tau\_two\_mul\_ge}, \lean{tau\_two\_mul\_eq\_iff} & Lemma \ref{lem:pow2}\\
\lean{eq\_of\_gadConds}, \lean{gadConds\_of\_eq} & Lemma \ref{lem:eqgadget}\\
\lean{row\_iff}, \lean{row\_depth}, \lean{primrec\_row} & Proposition \ref{prop:single}\\
\lean{graph\_sound}, \lean{graph\_complete} & Lemma \ref{lem:graph}, good numbers\\
\lean{square\_iff}, \lean{ldef\_square} & Theorem \ref{thm:sqtau}\\
\lean{Sieve.sum\_inv\_band\_le} & Lemma \ref{lem:cheb}\\
\lean{Sieve.trunc\_bonferroni}, \lean{Sieve.trunc\_sub\_le\_esym}, \lean{Sieve.esym\_le} & Lemma \ref{lem:bonf}\\
\lean{Sieve.abs\_sum\_term\_sub\_le}, \lean{Sieve.abs\_sum\_bands\_sub\_le} & Lemma \ref{lem:count}, expansion
in~\eqref{eq:sieve}\\
\lean{Sieve.exists\_sifted} & Proposition \ref{prop:sieve}\\
\lean{Sieve.exists\_base\_residue}, \lean{Sieve.exists\_lift}, \lean{Sieve.exists\_base} & Lemma \ref{lem:base}\\
\lean{Sieve.supply} & Theorem \ref{thm:supply}\\
\lean{single\_depth\_one\_tau\_undecidable} & Theorem A, undecidability\\
\lean{single\_depth\_one\_tau\_re} & Theorem A, computably enumerable sets\\
\lean{single\_depth\_one\_tau\_param\_undecidable} & Theorem A, one fixed equation\\
\lean{tau\_solvable\_re}, \lean{depth\_one\_tau\_iff\_re} & Theorem B\\
\lean{psi\_eq}, \lean{psi\_ge}, \lean{psi\_eq\_one\_iff}, \lean{semi\_of\_psi}, \lean{psi\_mul\_primes} & Lemma \ref{lem:psilevels}\\
\lean{psi\_test\_le}, \lean{psi\_test\_iff} & Lemma \ref{lem:psipow2}\\
\lean{mergeEq\_iff}, \lean{depth\_mergeEq}, \lean{primrec\_mergeEq} & Proposition \ref{prop:psisingle}\\
\lean{GreenTaoCor} & Theorem \ref{thm:gt} for polyhedral cones (hypothesis)\\
\lean{tie\_lemma}, \lean{tie\_sound}, \lean{pair\_complete} & Lemma \ref{lem:tie}, Corollary \ref{cor:tie}\\
\lean{block\_sound}, \lean{sqForm\_sound} & Lemma \ref{lem:block}, Theorem \ref{thm:sq}\\
\lean{Pattern}, \lean{sqForm\_complete} & Definition \ref{def:pattern}, Proposition \ref{prop:sqcomplete}\\
\lean{pattern\_of\_greenTao}, \lean{pattern\_P} & Proposition \ref{prop:pattern}\\
\lean{single\_sigma\_totient\_undecidable\_of\_greenTao}, \lean{single\_sigma\_totient\_re\_of\_greenTao},
\lean{single\_sigma\_totient\_param\_undecidable\_of\_greenTao} & Theorem C, part A\\
\lean{sigma\_totient\_solvable\_re}, \lean{depth\_one\_sigma\_totient\_iff\_re} & Theorem C, part B\\
\bottomrule
\end{tabular}
\caption{Main statements of the formalization.}\label{tab:lean}
\end{table}

The formal sieve follows Section~\ref{sec:supply} with one difference: the base set $R_0$ is the set of all residues
modulo $Q$ that satisfy Lemma~\ref{lem:base} for every $p\le P$, rather than one of them.

\subsection*{The formal statement}
The decision problem is stated as a property of equations given as data. Terms are coded by an explicit bijection
with $\N$ (a variable $x$ has code $4x$, a constant $n$ has code $4n+1$, a sum has code $4\langle a,b\rangle+2$ and
the unary function applied to a term has code $4a+3$, where $\langle\cdot,\cdot\rangle$ is Mathlib's pairing function), and an equation is a
pair of terms. Undecidability is the statement that no computable predicate, in Mathlib's sense, agrees with
solvability on the equations of depth at most one. The map of Proposition~\ref{prop:single} is formalized as a
primitive recursive function. The statement \lean{GreenTaoCor} was checked against Corollary~1.9 and Lemma~1.6 of
\cite{GT10}.

\subsection*{The DPRM theorem}
The formalization includes a proof of the DPRM theorem in its unary form, built on Carneiro's Lean proof that
exponentiation is Diophantine \cite{Car18}. Complete formal proofs of DPRM had earlier been given in Coq \cite{LWF19}
and Isabelle \cite{AFP-DPRM}, and, in Lean~4 with Mathlib, by Freer \cite{Freer26}.

\subsection*{Reproducibility}
The repository pins Lean~4.34.1 and Mathlib at commit \texttt{d13f23b}. The README gives the build and verification
commands; \lean{CheckAxioms.lean} prints the axioms of the ten main theorems. Nanoda, an independent
type checker, verified all 22,447 declarations in the export of these ten theorems and their dependencies, Mathlib
included, with only the three axioms above permitted.

\section{Open problems}\label{sec:open}

\begin{question}[{\cite[Question~10.1]{Jon26}}]\label{q:sigma}
Is solvability decidable for single equations $a_1\sigma(L_1)+\dots+a_k\sigma(L_k)=L_0$, where the $a_i$ are integers
and the $L_i$ are affine forms in the variables with coefficients in $\N$?
\end{question}

The proof of Theorem~A uses $\tau$ through a bounded-below test for powers of two, the bound $\tau(r)\le B$, and the
parity of $\tau$, which detects positive squares with few divisors at a fixed level. For $n\ge1$ we have
$\sigma(2n)\ge2\sigma(n)+1$, with equality exactly at powers of two \cite[Lemma~8.1]{Jon26}. We know no fixed level of a
bounded-below expression of depth one in $\sigma$ that accepts enough squares. In particular,
$\sigma(p^2)-p^2-1=p$ is unbounded. For $\sigma+\varphi$ the levels
of Lemma~\ref{lem:psilevels} give Theorem~C through the second construction.

\begin{question}
Can the use of Theorem~\ref{thm:gt} in the proof of Theorem~C be avoided? The forms in the proof of
Proposition~\ref{prop:pattern} include eight forms in the two variables $\beta,r$, so the pattern has complexity
greater than one in the sense of \cite{GT10}. The construction of Sections~\ref{sec:squares} and~\ref{sec:supply}
does not transfer directly: for distinct primes $p,q$,
\[\psi(p^2q^2)-2p^2q^2=(p^2+p+1)(q^2+q+1)+(p^2-p)(q^2-q)-2p^2q^2=(p+q)^2+(p+q)+1,\]
which is unbounded, so no fixed level of $E$ accepts the squares of all numbers with two prime factors.
\end{question}

\begin{question}
For which arithmetic functions $f$ is solvability of single $(+,f)$-equations of depth one undecidable? By the method
of Sections~\ref{sec:merge}--\ref{sec:supply} it suffices that there is a bounded-below test for powers of two, and
that for every $K$ fixed levels of bounded-below expressions of depth one in $f$ define a set of squares containing
every $m^2$ with $\Omega(m)\le K$, and a set of numbers with a bounded number of divisors containing every $m$ with
$\Omega(m)\le K$. By the method of Sections~\ref{sec:psi}--\ref{sec:gt} it suffices that there is such a test for
powers of two, and that two levels define the squares of primes and a set between the products of two distinct primes
and the numbers with four divisors.
\end{question}

\section*{Acknowledgements}
The elementary proof of Theorem~A, which replaces an earlier proof through Theorem~\ref{thm:gt}, was first proposed by
Codex (OpenAI, GPT-6.3 Astra). The results, proofs, Lean formalization and text were developed with substantial
assistance from the AI system Claude (Anthropic). The author checked the work and is responsible for its content.

\end{document}